\documentclass[a4paper,11pt]{article}
\usepackage[top=24mm,bottom=26mm,left=26mm,right=26mm,footskip=13mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}

\usepackage{booktabs,enumitem,needspace}
\usepackage{xcolor}
\definecolor{ink}{RGB}{21,57,81}
\definecolor{linkink}{RGB}{20,85,118}
\usepackage[unicode,colorlinks=true,urlcolor=linkink,citecolor=linkink,linkcolor=ink]{hyperref}
\hypersetup{pdfauthor={},pdftitle={An Explicit Pair of a Quadratic and a Cubic Form in 14 Variables with Only the Trivial Common Zero over Q2}}
\setlist{leftmargin=1.8em,topsep=.3em,itemsep=.25em,parsep=0pt}
\newcommand{\Heading}[1]{\Needspace{6\baselineskip}\section*{\color{ink}#1}}
\newcommand{\Subheading}[1]{\Needspace{4\baselineskip}\subsection*{#1}}
\begin{document}
\begin{center}
{\color{ink}\LARGE\bfseries An Explicit Pair of a Quadratic and a Cubic Form\\in $14$ Variables with Only the Trivial\\Common Zero over $\mathbb Q_2$\par}
\medskip{\large Siyuan Li\par}
\end{center}

\begingroup\small
\textbf{Abstract}: For $p = 2$ and $n = 14$, we construct an explicit pair of homogeneous integer forms—a quadratic form $Q$ ($8$ terms) and a cubic form $C$ ($35$ terms)—and prove by elementary $2$-adic congruences that for every $v \in \mathbb Z_2^{14}$, $(4 \mid Q(v) \land 8 \mid C(v)) \iff v \in 2\mathbb Z_2^{14}$. Homogeneous primitive normalization then shows that $x = 0$ is the unique common zero of $Q$ and $C$ in $\mathbb Q_2^{14}$. This refutes the universal statement that every quadratic and cubic form over $\mathbb Q_p$ in $n > 2^2 + 3^2 = 13$ variables share a nontrivial zero, establishing $V(1, 1, 0; 2) \ge 14$ and $V(1, 1, 0) \ge 14 > 13$ in the notation of Zahid (2009) and answering his question $V(1, 1, 0) = 13?$ in the negative. As a paper corollary, adding quadratic terms divisible by $4$ yields a variant $Q_{\mathrm{full}}$ of full rank $14$ over $\mathbb Q_2$.
\par\endgroup

\Needspace{6\baselineskip}\pdfbookmark[1]{1. Problem Statement and Literature Context}{sec7}
\Heading{1. Problem Statement and Literature Context}

\Subheading{1.1 Problem Statement}

Consider the following universal statement:

\textbf{Universal Statement}. For every prime $p$, every positive integer $n > 2^2 + 3^2 = 13$, and every pair of homogeneous polynomials $Q$ (of degree $2$) and $C$ (of degree $3$) in
\[
Q, C \in \mathbb Q_p[X_1, \ldots, X_n],
\]
there exists a vector $x \in \mathbb Q_p^n$ such that
\[
x \ne 0, \qquad Q(x) = C(x) = 0.
\]

Here $\mathbb Q_p$ denotes the field of $p$-adic numbers, and both forms must vanish simultaneously at the same nonzero vector $x \in \mathbb Q_p^n \setminus \{0\}$. Arbitrary $p$-adic coefficients are permitted, including cross terms, degenerate forms, and singular intersections; no diagonality, rank, smoothness, or complete-intersection hypotheses are imposed. The zero polynomial is regarded as homogeneous of any specified degree.

To refute this universal statement, it suffices to prove rigorously that there exist a prime $p$, an integer $n \ge 14$, and homogeneous forms $Q, C \in \mathbb Q_p[X_1, \ldots, X_n]$ of degrees $2$ and $3$ respectively whose unique common zero in $\mathbb Q_p^n$ is the zero vector (ruling out only nonzero rational or integral solutions does not suffice).

\Subheading{1.2 Literature Context}

As reported by Serge Lang and John T. Tate in their preface \hyperlink{ref1}{[1, p. x]} to \emph{The Collected Papers of Emil Artin}, Artin conjectured that $\mathbb Q_p$ is a $C_2$-field, meaning that every form of degree $d$ in $n > d^2$ variables over $\mathbb Q_p$ has a nontrivial zero. Lang \hyperlink{ref2}{[2]} proved that the Laurent series field $\mathbb F_q((t))$ is $C_2$. For the local problem with mixed degrees, we use the sum-of-squares threshold $n > \sum_i d_i^2$ stated in Zahid \hyperlink{ref11}{[11, p. 2441]}, equation (5) (\href{https://arxiv.org/pdf/0807.2079v1\#page=3}{preprint, PDF p. 3}).

Classical positive results establish the sum-of-squares threshold for single quadratic forms ($n > 4$, Hasse \hyperlink{ref3}{[3]}), single cubic forms ($n > 9$, Dem'yanov \hyperlink{ref4}{[4]} for $p \ne 3$, and Lewis \hyperlink{ref5}{[5]}, Springer \hyperlink{ref6}{[6]} for all primes), pairs of quadratic forms ($n > 8$, Dem'yanov \hyperlink{ref7}{[7]}, Birch–Lewis–Murphy \hyperlink{ref8}{[8]}), and any fixed degree tuple over $\mathbb Q_p$ for all sufficiently large primes $p$ (Ax–Kochen \hyperlink{ref9}{[9]}). In the negative direction, Terjanian \hyperlink{ref10}{[10]} disproved Artin's single-form $C_2$ conjecture by constructing a quartic form in $18$ variables with only the trivial zero in $\mathbb Q_2$.

For systems of forms over $\mathbb Q_p$, Jahan Zahid \hyperlink{ref11}{[11, p. 2441]} (\href{https://arxiv.org/pdf/0807.2079v1\#page=3}{preprint, PDF p. 3}) defines $V(r_d, \ldots, r_1)$ (and $V(r_d, \ldots, r_1; p)$ for a fixed prime $p$) to be the least integer $V$ such that every system of $r_1, \ldots, r_d$ forms of degrees $1, \ldots, d$ in $n$ variables over $\mathbb Q_p$ has a nontrivial common zero whenever $n > V$. The notation without a specified $p$ denotes the bound uniform over all primes. Immediately before Theorem 3, Zahid \hyperlink{ref11}{[11, p. 2441]} (\href{https://arxiv.org/pdf/0807.2079v1\#page=4}{preprint, PDF p. 4}) explicitly asks whether $V(1, 1, 0) = 13$ and $V(2, 0, 0) = 18$, and then proves in Theorem 3 and Corollary 1 that $V(1, 1, 0; p) \le 19$ for all $p \ne 3$ (noting also the uniform bound $V(1, 1, 0) \le 22$ obtainable via the methods of Leep and Schmidt \hyperlink{ref12}{[12]}). Subsequently, Zahid \hyperlink{ref13}{[13, Theorem 1]} (\href{https://arxiv.org/pdf/1001.1055v1\#page=1}{arXiv:1001.1055v1, PDF p. 1}) proved that every pair of a cubic and a quadratic form in $n \ge 14$ variables over a $p$-adic field has a nontrivial zero whenever the residue field cardinality satisfies $q > 293$; Jan Henrik Dumke \hyperlink{ref14}{[14, Introduction, Theorem 2]} (\href{https://ediss.uni-goettingen.de/bitstream/11858/00-1735-0000-0023-992F-5/1/Diophantine\%20Equations\%20in\%20Many\%20Variables.pdf\#page=10}{PDF p. 10 / printed p. 3}) sharpened this sufficient condition to $q > 37$ and residue characteristic at least $13$, covering all $p \ge 41$ over $\mathbb Q_p$. By contrast, under the additional restriction to diagonal forms, Wooley \hyperlink{ref15}{[15]} (\href{https://www.math.purdue.edu/~twooley/publ/20140428pde.pdf\#page=2}{author's version, p. 2}) recalls that pairs of a diagonal cubic and a diagonal quadratic as in (1.1) have a nontrivial solution over each $\mathbb Q_p$ in at least $11$ variables, citing \hyperlink{ref16}{[16]}.

The explicit $14$-variable counterexample $(Q, C)$ over $\mathbb Q_2$ constructed below demonstrates that cross terms permit a $14$-variable pair of a quadratic and a cubic form to have only the trivial common zero in $\mathbb Q_2^{14}$. Consequently, $V(1, 1, 0; 2) \ge 14$ and $V(1, 1, 0) \ge 14 > 13$, refuting the universal statement above and answering Zahid's \hyperlink{ref11}{[11, p. 2441]} question $V(1, 1, 0) = 13?$ in the negative.

\Needspace{6\baselineskip}\pdfbookmark[1]{2. Explicit Construction and Main Theorem}{sec38}
\Heading{2. Explicit Construction and Main Theorem}

Set $p = 2$ and $n = 14$. Order the $14$ variables as
\[
v = (X_1, \ldots, X_{14}) = (a, b, c, d, e, f, s, t, z_1, z_2, z_3, k_1, k_2, k_3),
\]
and abbreviate $z = (z_1, z_2, z_3)$ and $k = (k_1, k_2, k_3)$. First define two auxiliary homogeneous cubic polynomials with integer coefficients:
\[
\begin{aligned}
N(i, j, l) &:= i^3 + j^3 + l^3 + i^2 j + i^2 l + j^2 l + i j l,\\
P(a, b, c, d) &:= N(a, b, c) + d^3 + a^2 d + b^2 d + c^2 d + a b d + a c d + b c d.
\end{aligned}
\]
Define the quadratic form $Q \in \mathbb Z[X_1, \ldots, X_{14}] \subset \mathbb Q_2[X_1, \ldots, X_{14}]$ and the cubic form $C \in \mathbb Z[X_1, \ldots, X_{14}] \subset \mathbb Q_2[X_1, \ldots, X_{14}]$ by
\[
\boxed{
\begin{aligned}
Q(v) &:= ab + cd + e^2 + ef + f^2 + 2(s^2 + st + t^2),\\
C(v) &:= ab(a + b) + cd(c + d) + ef(e + f)\\
&\quad + 2\bigl(P(a, b, c, d) + s^3 + s^2 t + t^3\bigr) \\
    &\quad + N(z_1, z_2, z_3) + 4 N(k_1, k_2, k_3).
\end{aligned}}
\]

For unambiguous term-by-term verification, the complete monomial expansions (all omitted monomials having coefficient $0$) are:

\textbf{$Q(v)$ ($8$ monomials, each of degree $2$)}:
\[
Q(v) = ab + cd + e^2 + ef + f^2 + 2s^2 + 2st + 2t^2.
\]
\textbf{$C(v)$ ($35$ monomials, each of degree $3$)}:
\[
\begin{aligned}
C(v) &= 2a^3 + 3a^2 b + ab^2 + 2b^3 + 2a^2 c + 2a^2 d + 2b^2 c + 2b^2 d\\
&\quad + 2abc + 2abd + 2acd + 2bcd + 2c^3 + 3c^2 d + cd^2 + 2d^3\\
&\quad + e^2 f + ef^2 + 2s^3 + 2s^2 t + 2t^3\\
&\quad + z_1^3 + z_2^3 + z_3^3 + z_1^2 z_2 + z_1^2 z_3 + z_2^2 z_3 + z_1 z_2 z_3\\
&\quad + 4k_1^3 + 4k_2^3 + 4k_3^3 + 4k_1^2 k_2 + 4k_1^2 k_3 + 4k_2^2 k_3 + 4k_1 k_2 k_3.
\end{aligned}
\]

\Needspace{9\baselineskip}
\textbf{Main Theorem}. Let $Q, C \in \mathbb Q_2[X_1, \ldots, X_{14}]$ be defined as above. Then:
\begin{enumerate}
\item $Q$ is homogeneous of degree $2$ and $C$ is homogeneous of degree $3$, both with coefficients in $\mathbb Z \subset \mathbb Q_2$;
\item For every $x \in \mathbb Q_2^{14}$,
\[
\bigl(Q(x) = 0 \ \land\ C(x) = 0\bigr) \ \Longleftrightarrow\ x = 0.
\]
\end{enumerate}

Consequently, the universal statement in Section 1 is \textbf{false}, and in the notation of Zahid \hyperlink{ref11}{[11]} we have $V(1, 1, 0; 2) \ge 14$ and $V(1, 1, 0) \ge 14 > 13$.

\Needspace{6\baselineskip}\pdfbookmark[1]{3. Elementary Congruence Lemmas over Z2}{sec89}
\Heading{3. Elementary Congruence Lemmas over $\mathbb Z_2$}

Let $\mathbb Z_2 \subset \mathbb Q_2$ denote the ring of $2$-adic integers and let $v_2 : \mathbb Q_2^\times \to \mathbb Z$ be the normalized $2$-adic valuation (satisfying $v_2(2) = 1$ and $v_2(xy) = v_2(x) + v_2(y)$), so that $\mathbb Z_2 = \{w \in \mathbb Q_2 : w = 0 \text{ or } v_2(w) \ge 0\}$. For $w, x, y \in \mathbb Z_2$ and an integer $r \ge 1$, we write $2^r \mid w$ for $w \in 2^r \mathbb Z_2$, and $x \equiv y \pmod{2^r}$ for $x - y \in 2^r \mathbb Z_2$.

Since $\mathbb Z_2 / 2\mathbb Z_2 \cong \mathbb F_2$, every $w \in \mathbb Z_2$ has a unique parity representative $\epsilon_w \in \{0, 1\} \subset \mathbb Z \subset \mathbb Z_2$ such that $w - \epsilon_w \in 2\mathbb Z_2$, i.e., $w = \epsilon_w + 2m$ for some $m \in \mathbb Z_2$. For $a, b, c, d, e, f \in \mathbb Z_2$, we write
\[
A := \epsilon_a, \quad B := \epsilon_b, \quad J := \epsilon_c, \quad D := \epsilon_d, \quad E := \epsilon_e, \quad F := \epsilon_f \in \{0, 1\}
\]
(using $J = \epsilon_c$ to avoid collision with the cubic form $C$).

\Subheading{Lemma 1 (Homogeneity and Integer Scaling)}

$Q \in \mathbb Z[X_1, \ldots, X_{14}]$ is homogeneous of degree $2$ and $C \in \mathbb Z[X_1, \ldots, X_{14}]$ is homogeneous of degree $3$. In particular, for all $\lambda \in \mathbb Q_2$ and $x \in \mathbb Q_2^{14}$,
\[
Q(\lambda x) = \lambda^2 Q(x), \qquad C(\lambda x) = \lambda^3 C(x).
\]
Moreover, any homogeneous polynomial $F$ of degree $r \ge 1$ with integer coefficients takes values in $2^r \mathbb Z_2$ whenever all of its arguments lie in $2\mathbb Z_2$.

\textbf{Proof}. Immediate by inspecting the $8$ degree-$2$ integer monomials of $Q$ and the $35$ degree-$3$ integer monomials of $C$, together with $F(2u_1, \ldots, 2u_m) = 2^r F(u_1, \ldots, u_m) \in 2^r \mathbb Z_2$ for $u_1, \ldots, u_m \in \mathbb Z_2$. \unskip\nobreak\hfill$\square$

\Subheading{Lemma 2 (Mod-$2$ Indicator Identities for $N$ and $P$)}

\begin{enumerate}
\item For all $i, j, l \in \mathbb Z_2$,
\[
N(i, j, l) \equiv 1 + (1 + \epsilon_i)(1 + \epsilon_j)(1 + \epsilon_l) \pmod 2.
\]
Hence $2 \mid N(i, j, l)$ if and only if $i, j, l \in 2\mathbb Z_2$.
\item For all $a, b, c, d \in \mathbb Z_2$,
\[
P(a, b, c, d) \equiv \mathbf{1}_{(A, B, J, D) \ne (0, 0, 0, 0)} + ABJD \pmod 2,
\]
where $\mathbf{1}_{(A, B, J, D) \ne (0, 0, 0, 0)}$ equals $0$ when $(A, B, J, D) = (0, 0, 0, 0)$ and $1$ otherwise.
\end{enumerate}

\textbf{Proof}. For every $w \in \mathbb Z_2$ we have $w \equiv \epsilon_w \pmod 2$, and for $\epsilon \in \{0, 1\}$ we have $\epsilon^3 = \epsilon^2 = \epsilon$.

\begin{enumerate}
\item Reducing $N(i, j, l)$ modulo $2$ and using $2 \equiv 0 \pmod 2$ gives
\[
\begin{aligned}
N(i, j, l) &\equiv \epsilon_i + \epsilon_j + \epsilon_l + \epsilon_i \epsilon_j + \epsilon_i \epsilon_l + \epsilon_j \epsilon_l + \epsilon_i \epsilon_j \epsilon_l\\
&\equiv 1 + (1 + \epsilon_i)(1 + \epsilon_j)(1 + \epsilon_l) \pmod 2.
\end{aligned}
\]
Since $1 + \epsilon \in \{1, 2\}$ for $\epsilon \in \{0, 1\} \subset \mathbb Z$, the integer product $(1 + \epsilon_i)(1 + \epsilon_j)(1 + \epsilon_l)$ is congruent to $1 \pmod 2$ if and only if all three factors are odd (i.e., $\epsilon_i = \epsilon_j = \epsilon_l = 0$), and is even otherwise. Hence $1 + (1 + \epsilon_i)(1 + \epsilon_j)(1 + \epsilon_l) \equiv 0 \pmod 2$, i.e., $2 \mid N(i, j, l)$, if and only if $\epsilon_i = \epsilon_j = \epsilon_l = 0$, meaning $i, j, l \in 2\mathbb Z_2$.
\item Similarly, reducing the $14$ monomials of $P(a, b, c, d)$ modulo $2$ (using $x^3 \equiv x^2 \equiv x \pmod 2$) gives
\[
\begin{aligned}
P(a, b, c, d) &\equiv (A + B + J + AB + AJ + BJ + ABJ)\\
&\quad + (D + AD + BD + JD + ABD + AJD + BJD)\\
&\equiv \bigl(1 + (1 + A)(1 + B)(1 + J)(1 + D)\bigr) + ABJD \pmod 2.
\end{aligned}
\]
Expanding $(1 + A)(1 + B)(1 + J)(1 + D)$ produces the constant $1$, all $14$ nonempty proper squarefree products of $\{A, B, J, D\}$, and $ABJD$; adding $1 + ABJD$ cancels $1$ and $ABJD$ modulo $2$, leaving exactly those $14$ terms. Just as in Part (1), each factor $1 + A, 1 + B, 1 + J, 1 + D$ lies in $\{1, 2\}$, so their integer product is congruent to $1 \pmod 2$ if and only if $A = B = J = D = 0$ and is even otherwise. Consequently $1 + (1 + A)(1 + B)(1 + J)(1 + D) \equiv \mathbf{1}_{(A, B, J, D) \ne (0, 0, 0, 0)} \pmod 2$, and the claim follows. \unskip\nobreak\hfill$\square$
\end{enumerate}

\Subheading{Lemma 3 (Mod-$4$ Identities and the $(s, t)$-Block)}

\begin{enumerate}
\item For all $u, w \in \mathbb Z_2$,
\[
u w (u + w - 1) \equiv \epsilon_u \epsilon_w \pmod 4, \qquad u^2 \equiv \epsilon_u \pmod 4.
\]
\item For all $s, t \in \mathbb Z_2$,
\[
s^3 + s^2 t + t^3 \equiv s^2 + st + t^2 \pmod 2,
\]
so $2(s^3 + s^2 t + t^3) \equiv 2(s^2 + st + t^2) \pmod 4$. Moreover, $2 \mid (s^2 + st + t^2)$ if and only if $s, t \in 2\mathbb Z_2$.
\end{enumerate}

\Needspace{4\baselineskip}
\textbf{Proof}.

\begin{enumerate}
\item Write $u = \epsilon_u + 2m$ and $w = \epsilon_w + 2n$ with $m, n \in \mathbb Z_2$.
\par First, $u^2 = \epsilon_u^2 + 4\epsilon_u m + 4m^2 \equiv \epsilon_u^2 = \epsilon_u \pmod 4$.
\par For $u w (u + w - 1)$, consider the parity cases:
\begin{itemize}[leftmargin=1.1em]
\item If $\epsilon_u = 0$, then $u = 2m$. Since $w(w - 1) \equiv \epsilon_w(\epsilon_w - 1) = 0 \pmod 2$, we have $w(2m + w - 1) = 2mw + w(w - 1) \in 2\mathbb Z_2$, so $u w (u + w - 1) \in 4\mathbb Z_2$, matching $\epsilon_u \epsilon_w = 0$.
\item If $\epsilon_w = 0$, the same holds by symmetry in $u$ and $w$.
\item If $\epsilon_u = \epsilon_w = 1$, then $u = 1 + 2m$ and $w = 1 + 2n$, so $u + w - 1 = 1 + 2(m + n)$ and $uw = 1 + 2(m + n) + 4mn \equiv 1 + 2(m + n) \pmod 4$. Multiplying both sides by $u + w - 1 \in \mathbb Z_2$ gives
\[
\begin{aligned}
u w (u + w - 1) &\equiv \bigl(1 + 2(m + n)\bigr)^2\\
    &= 1 + 4(m + n) + 4(m + n)^2 \equiv 1 = \epsilon_u \epsilon_w \pmod 4.
\end{aligned}
\]
\end{itemize}
\item Reducing modulo $2$ via $x^3 \equiv x^2 \equiv x \pmod 2$ gives
\[
s^3 + s^2 t + t^3 \equiv \epsilon_s + \epsilon_s \epsilon_t + \epsilon_t \equiv s^2 + st + t^2 \pmod 2.
\]
Multiplying by $2$ yields $2(s^3 + s^2 t + t^3) - 2(s^2 + st + t^2) \in 4\mathbb Z_2$. Moreover, on $(\epsilon_s, \epsilon_t) = (0,0), (1,0), (0,1), (1,1)$, the integer $\epsilon_s + \epsilon_s \epsilon_t + \epsilon_t$ equals $0, 1, 1, 3$ (congruent to $0, 1, 1, 1 \pmod 2$), so $2 \mid (s^2 + st + t^2)$ if and only if $\epsilon_s = \epsilon_t = 0$, i.e., $s, t \in 2\mathbb Z_2$. \unskip\nobreak\hfill$\square$
\end{enumerate}

\Needspace{6\baselineskip}\pdfbookmark[1]{4. Congruence Descent, Proof of the Main Theorem, and Full-Rank Corollary}{sec173}
\Heading{4. Congruence Descent, Proof of the Main Theorem, \\and Full-Rank Corollary}

\Subheading{Theorem 1 (Mod-$(4, 8)$ Descent over $\mathbb Z_2^{14}$)}

For every $v = (a, b, c, d, e, f, s, t, z_1, z_2, z_3, k_1, k_2, k_3) \in \mathbb Z_2^{14}$,
\[
\bigl(4 \mid Q(v) \ \land\ 8 \mid C(v)\bigr) \ \Longleftrightarrow\ v \in 2\mathbb Z_2^{14}.
\]

\textbf{Proof}. ($\Leftarrow$) Immediate from Lemma 1 by homogeneity.

($\Rightarrow$) Assume $v \in \mathbb Z_2^{14}$ satisfies $4 \mid Q(v)$ and $8 \mid C(v)$. We deduce that all $14$ coordinates lie in $2\mathbb Z_2$ in four steps.

\textbf{Step 1 ($z_1, z_2, z_3 \in 2\mathbb Z_2$)}. For any $u, w \in \mathbb Z_2$, we have $u w (u + w) \equiv \epsilon_u \epsilon_w (\epsilon_u + \epsilon_w) \equiv 0 \pmod 2$ (the product vanishes if $\epsilon_u = 0$ or $\epsilon_w = 0$, and $\epsilon_u + \epsilon_w = 2 \equiv 0 \pmod 2$ if $\epsilon_u = \epsilon_w = 1$). Hence $ab(a + b), cd(c + d), ef(e + f) \in 2\mathbb Z_2$. Since every remaining non-$z$ term of $C(v)$ carries an explicit factor of $2$ or $4$, and $2 \mid 8 \mid C(v)$, it follows that
\[
\begin{aligned}
N(z_1, z_2, z_3) &= C(v) - \Bigl(ab(a + b) + cd(c + d) + ef(e + f)\\
    &\quad + 2\bigl(P(a, b, c, d) + s^3 + s^2 t + t^3\bigr)\\
    &\quad + 4N(k_1, k_2, k_3)\Bigr) \in 2\mathbb Z_2.
\end{aligned}
\]
By Lemma 2(1), $z_1, z_2, z_3 \in 2\mathbb Z_2$. By Lemma 1, $8 \mid N(z_1, z_2, z_3)$, and in particular $4 \mid N(z_1, z_2, z_3)$.

\textbf{Step 2 ($a, b, c, d, e, f \in 2\mathbb Z_2$)}. Since $4 \mid Q(v)$ and $4 \mid 8 \mid C(v)$, we have $C(v) - Q(v) \equiv 0 \pmod 4$. Grouping $C(v) - Q(v)$ into five pairwise disjoint variable blocks gives the exact polynomial identity
\[
\begin{aligned}
C(v) - Q(v) &= \bigl(ab(a + b - 1) + cd(c + d - 1) + 2P(a, b, c, d)\bigr)\\
&\quad + \bigl(ef(e + f - 1) - e^2 - f^2\bigr)\\
&\quad + \bigl(2(s^3 + s^2 t + t^3) - 2(s^2 + st + t^2)\bigr)\\
&\quad + N(z_1, z_2, z_3) + 4N(k_1, k_2, k_3).
\end{aligned}
\]
Applying Lemma 3 and Step 1 block by block:
\begin{itemize}
\item $ab(a + b - 1) \equiv AB \pmod 4$ and $cd(c + d - 1) \equiv JD \pmod 4$;
\item $ef(e + f - 1) - e^2 - f^2 \equiv EF - E - F = -(E + F - EF) \pmod 4$;
\item $2(s^3 + s^2 t + t^3) - 2(s^2 + st + t^2) \equiv 0 \pmod 4$;
\item $N(z_1, z_2, z_3) \equiv 0 \pmod 4$ and $4N(k_1, k_2, k_3) \equiv 0 \pmod 4$.
\end{itemize}

Define the ordinary integers
\[
T := AB + JD \in \{0, 1, 2\}, \qquad \delta := E + F - EF \in \{0, 1\},
\]
and $p_0 := \epsilon_{P(a, b, c, d)} \in \{0, 1\}$. On $(E, F) = (0,0), (1,0), (0,1), (1,1)$ we have $\delta = 0, 1, 1, 1$, so $\delta \in \{0, 1\}$ and $\delta = 0 \iff E = F = 0$. Since $P(a, b, c, d) - p_0 \in 2\mathbb Z_2$, we have $2P(a, b, c, d) \equiv 2p_0 \pmod 4$. As $4\mathbb Z_2 \cap \mathbb Z = 4\mathbb Z$, the congruence $C(v) - Q(v) \equiv 0 \pmod 4$ reduces to the integer congruence
\[
T + 2p_0 \equiv \delta \pmod 4.
\]

Suppose for contradiction that $(A, B, J, D) \ne (0, 0, 0, 0)$. By Lemma 2(2), $p_0 \equiv 1 + ABJD \pmod 2$. Checking all three possibilities for $T$:
\begin{itemize}
\item If $T = 0$, then $AB = JD = 0$, so $ABJD = 0$, $p_0 = 1$, and $T + 2p_0 = 2 \equiv 2 \pmod 4$;
\item If $T = 1$, then one of $AB, JD$ is $0$, so $ABJD = 0$, $p_0 = 1$, and $T + 2p_0 = 3 \equiv 3 \pmod 4$;
\item If $T = 2$, then $AB = JD = 1$, so $A = B = J = D = 1$, $ABJD = 1$, $p_0 = 0$, and $T + 2p_0 = 2 \equiv 2 \pmod 4$.
\end{itemize}

In every case $(T + 2p_0) \bmod 4 \in \{2, 3\}$, contradicting $T + 2p_0 \equiv \delta \in \{0, 1\} \pmod 4$. Hence $(A, B, J, D) = (0, 0, 0, 0)$, i.e., $a, b, c, d \in 2\mathbb Z_2$.

Substituting $(A, B, J, D) = (0, 0, 0, 0)$ back yields $T = 0$ and $p_0 = 0$ (by Lemma 2(2)), hence $0 \equiv \delta \pmod 4$. Since $\delta \in \{0, 1\}$, we conclude $\delta = 0$, so $E = F = 0$, i.e., $e, f \in 2\mathbb Z_2$.

\textbf{Step 3 ($s, t \in 2\mathbb Z_2$)}. By Step 2, $a, b, c, d, e, f \in 2\mathbb Z_2$, so $ab + cd + e^2 + ef + f^2 \in 4\mathbb Z_2$ by Lemma 1. Since $4 \mid Q(v)$,
\[
2(s^2 + st + t^2) = Q(v) - (ab + cd + e^2 + ef + f^2) \in 4\mathbb Z_2.
\]
Cancelling $2$ in the integral domain $\mathbb Z_2$ gives $s^2 + st + t^2 \in 2\mathbb Z_2$. By Lemma 3(2), $s, t \in 2\mathbb Z_2$.

\textbf{Step 4 ($k_1, k_2, k_3 \in 2\mathbb Z_2$)}. All $11$ variables $a, b, c, d, e, f, s, t, z_1, z_2, z_3$ now lie in $2\mathbb Z_2$. Since $C(v) - 4N(k_1, k_2, k_3)$ is a homogeneous integer cubic in these $11$ variables, Lemma 1 yields $C(v) - 4N(k_1, k_2, k_3) \in 8\mathbb Z_2$. Combining with $8 \mid C(v)$ gives
\[
4N(k_1, k_2, k_3) = C(v) - \bigl(C(v) - 4N(k_1, k_2, k_3)\bigr) \in 8\mathbb Z_2.
\]
Cancelling $4$ in the integral domain $\mathbb Z_2$ gives $N(k_1, k_2, k_3) \in 2\mathbb Z_2$. By Lemma 2(1), $k_1, k_2, k_3 \in 2\mathbb Z_2$.

Thus all $14$ coordinates belong to $2\mathbb Z_2$, i.e., $v \in 2\mathbb Z_2^{14}$. \unskip\nobreak\hfill$\square$

\Subheading{Proof of the Main Theorem}

\textbf{Proof}. Part (1) is Lemma 1, which also gives $Q(0) = C(0) = 0$. For the forward implication of Part (2), suppose for contradiction that there exists $x = (x_1, \ldots, x_{14}) \in \mathbb Q_2^{14} \setminus \{0\}$ such that $Q(x) = C(x) = 0$.

Since $x \ne 0$, the finite set $S := \{i \in \{1, \ldots, 14\} : x_i \ne 0\}$ is nonempty, so we may set
\[
m := \min_{i \in S} v_2(x_i) \in \mathbb Z
\]
and choose $i_0 \in S$ with $v_2(x_{i_0}) = m$. Define $v := 2^{-m} x \in \mathbb Q_2^{14}$. Then:

\begin{itemize}
\item For every $i \in \{1, \ldots, 14\}$, either $x_i = 0$ (so $v_i = 0 \in \mathbb Z_2$) or $x_i \ne 0$ (so $v_i \ne 0$ and $v_2(v_i) = v_2(x_i) - m \ge 0$, whence $v_i \in \mathbb Z_2$). Hence $v \in \mathbb Z_2^{14}$.
\item For $i = i_0$, we have $v_{i_0} \ne 0$ and $v_2(v_{i_0}) = m - m = 0$. Since every nonzero element of $2\mathbb Z_2$ has $2$-adic valuation at least $1$, we have $v_{i_0} \notin 2\mathbb Z_2$, so $v \notin 2\mathbb Z_2^{14}$.
\item By Lemma 1,
\[
Q(v) = 2^{-2m} Q(x) = 0 \in 4\mathbb Z_2, \qquad C(v) = 2^{-3m} C(x) = 0 \in 8\mathbb Z_2.
\]
\end{itemize}

Theorem 1 then forces $v \in 2\mathbb Z_2^{14}$, a contradiction. Hence $x = 0$ is the unique common zero of $Q$ and $C$ in $\mathbb Q_2^{14}$. Taking $p = 2$ and $n = 14$ refutes the universal statement in Section 1 and establishes $V(1, 1, 0; 2) \ge 14$ and $V(1, 1, 0) \ge 14 > 13$. \unskip\nobreak\hfill$\square$

\Subheading{Corollary 1 (Full-Rank Quadratic Variant)}

Define the homogeneous integer quadratic form
\[
Q_{\mathrm{full}}(v) := Q(v) + 4(z_1^2 + z_2^2 + z_3^2 + k_1^2 + k_2^2 + k_3^2).
\]
Then $Q_{\mathrm{full}}$ has full rank $14$ over $\mathbb Q_2$, and $(Q_{\mathrm{full}}, C)$ likewise has only the trivial common zero $x = 0$ in $\mathbb Q_2^{14}$.

\textbf{Proof}. For every $v \in \mathbb Z_2^{14}$,
\[
Q_{\mathrm{full}}(v) - Q(v) = 4(z_1^2 + z_2^2 + z_3^2 + k_1^2 + k_2^2 + k_3^2) \in 4\mathbb Z_2,
\]
so the congruence modulo $4$ is unchanged ($Q_{\mathrm{full}}(v) \equiv Q(v) \pmod 4$, hence $4 \mid Q_{\mathrm{full}}(v) \iff 4 \mid Q(v)$). Consequently, the descent criterion (Theorem 1) and the primitive normalization conclusion (Main Theorem) remain valid for $(Q_{\mathrm{full}}, C)$: for all $v \in \mathbb Z_2^{14}$, $(4 \mid Q_{\mathrm{full}}(v) \land 8 \mid C(v)) \iff v \in 2\mathbb Z_2^{14}$, and therefore $Q_{\mathrm{full}}(x) = C(x) = 0$ has only the trivial zero $x = 0$ in $\mathbb Q_2^{14}$.

For the rank, the $14 \times 14$ Hessian matrix $H_{ij} := \frac{\partial^2 Q_{\mathrm{full}}}{\partial X_i \partial X_j}$ is block-diagonal in the variable ordering $(a,b),\allowbreak(c,d),\allowbreak(e,f),\allowbreak(s,t),\allowbreak(z_1,z_2,z_3,k_1,k_2,k_3)$, with diagonal blocks
\[
\begin{pmatrix} 0 & 1 \\ 1 & 0 \end{pmatrix}, \quad
\begin{pmatrix} 0 & 1 \\ 1 & 0 \end{pmatrix}, \quad
\begin{pmatrix} 2 & 1 \\ 1 & 2 \end{pmatrix}, \quad
\begin{pmatrix} 4 & 2 \\ 2 & 4 \end{pmatrix}, \quad
8 I_6.
\]
Its determinant is
\[
\det(H) = (-1)(-1)(3)(12) \cdot 8^6 = 36 \cdot 2^{18} = 9 \cdot 2^{20} = 9{,}437{,}184 \ne 0,
\]
so $\operatorname{rank}(Q_{\mathrm{full}}) = 14$ over $\mathbb Q_2$ (by contrast, the leading $8 \times 8$ block Hessian of the eight-term form $Q$ has determinant $36 \ne 0$ while its remaining $6$ rows and columns vanish, giving $\operatorname{rank}(Q) = 8$). \unskip\nobreak\hfill$\square$

\textbf{Remark}. The full-rank variant $Q_{\mathrm{full}}$ is recorded here purely as a paper corollary; the main theorem and any machine-checked formalization scope target the primary counterexample consisting of the eight-term form $Q$ and the $35$-term form $C$.

\clearpage
\Needspace{6\baselineskip}\pdfbookmark[1]{5. Independent Computational Verification}{sec290}
\Heading{5. Independent Computational Verification}

The paper proof in Sections 3–4 is completely self-contained and relies on no computer calculations. As an independent reproducible check, the public script \texttt{scripts/check\_public.py} uses only the Python 3 standard library and exact arbitrary-precision integer arithmetic; Python 3.10 or later is recommended (tested). All checks are implemented as explicit runtime tests (with no Python \texttt{assert} statements), so every verification executes in full under both standard execution and Python optimization mode (\texttt{-O}). \textbf{Scope note}: the script checks its internal hard-coded coefficient tables and block formulas for $Q$, $C$, and $Q_{\mathrm{full}}$; it does not parse the Markdown source of this paper or extract formulas automatically from the paper text.

Run from the root of the accompanying repository:

\begin{verbatim}
python -I -B -X utf8 scripts/check_public.py
\end{verbatim}

The script executes five independent checks:

\begin{enumerate}
\item \textbf{Coefficient tables and homogeneity}: symbolically expands the block definitions via $N$ and $P$ and verifies exact monomial-by-monomial agreement with the hard-coded $8$-term table for $Q$ and $35$-term table for $C$, checking $14$ variables, nonzero integer coefficients, absence of duplicate monomials, homogeneous degrees $2$ and $3$, and homogeneous scaling on sample vectors.
\begingroup\raggedright
\item \textbf{Elementary congruence lemmas}: exhaustively checks Lemmas 2 and 3 over $(\mathbb Z/2\mathbb Z)^3$, $(\mathbb Z/2\mathbb Z)^4$, $(\mathbb Z/4\mathbb Z)^2$, $\mathbb Z/4\mathbb Z$, and $(\mathbb Z/2\mathbb Z)^2$, together with all $2^6 = 64$ parity tuples $(A, B, J, D, E, F) \in \{0, 1\}^6$ for $T + 2p_0 - \delta \pmod 4$.
\par\endgroup
\item \textbf{Unpruned direct brute force}: checks all $2{,}048$ points in $(\mathbb Z/2\mathbb Z)^{11}$ for $2 \mid C \Rightarrow 2 \mid z$; all $65{,}536$ points in $(\mathbb Z/4\mathbb Z)^8$ (with $z = k = 0$) for $4 \mid Q \land 4 \mid C$, confirming exactly $2^8 = 256$ all-even hits and $0$ primitive hits; and all $8$ points in $(\mathbb Z/2\mathbb Z)^3$ for $8 \mid 4N(k) \Rightarrow 2 \mid k$.
\item \textbf{Unpruned disjoint-block dynamic programming over $(\mathbb Z/8\mathbb Z)^{14}$}: verifies that \texttt{Q\_TABLE} and \texttt{C\_TABLE} contain no cross-block monomials and checks exact agreement of each block function against the full tables on $\{0, 1, 2, 3\}^{\text{block size}}$ (establishing exact polynomial identity in degree $\le 3$), then counts all $8^{14} = 4{,}398{,}046{,}511{,}104$ residue tuples without pruning, confirming exactly $4^{14} = 268{,}435{,}456$ all-even solutions and $0$ primitive solutions to $4 \mid Q \land 8 \mid C$.
\item \textbf{Full-rank corollary}: constructs the $14 \times 14$ integer Hessian $H$ directly from the coefficient table of $Q_{\mathrm{full}}$, checks symmetry, tests $v^\top H v = 2 Q_{\mathrm{full}}(v)$ on two test vectors, and computes the exact integer determinant $\det(H) = 9 \cdot 2^{20} = 9{,}437{,}184$ (and leading $8 \times 8$ block determinant $36$) by Bareiss elimination.
\end{enumerate}

\clearpage
\Needspace{6\baselineskip}\pdfbookmark[1]{6. References}{sec310}
\Heading{6. References}

\small\raggedright
\begin{enumerate}[label={[\arabic*]},leftmargin=2.5em,itemsep=.45em]
\item \hypertarget{ref1}{}S. Lang and J. T. Tate, Preface, in E. Artin, \emph{The Collected Papers of Emil Artin}, Addison–Wesley, Reading, Mass., 1965, p. x.
\item \hypertarget{ref2}{}S. Lang, \emph{On quasi algebraic closure}, Ann. of Math. (2) \textbf{55} (1952), 373–390.
\item \hypertarget{ref3}{}H. Hasse, \emph{Darstellbarkeit von Zahlen durch quadratische Formen in einem beliebigen algebraischen Zahlkörper}, J. Reine Angew. Math. \textbf{153} (1924), 113–130.
\item \hypertarget{ref4}{}V. B. Dem'yanov, \emph{On cubic forms in discretely normed fields}, Dokl. Akad. Nauk SSSR (N.S.) \textbf{74} (1950), 889–891.
\item \hypertarget{ref5}{}D. J. Lewis, \emph{Cubic homogeneous polynomials over $p$-adic number fields}, Ann. of Math. (2) \textbf{56} (1952), 473–478.
\item \hypertarget{ref6}{}T. A. Springer, \emph{Some properties of cubic forms over fields with a discrete valuation}, Nederl. Akad. Wetensch. Proc. Ser. A \textbf{58} = Indag. Math. \textbf{17} (1955), 512–516.
\item \hypertarget{ref7}{}V. B. Dem'yanov, \emph{Pairs of quadratic forms over a complete field with discrete norm with a finite field of residue classes}, Izv. Akad. Nauk SSSR Ser. Mat. \textbf{20} (1956), 307–324.
\item \hypertarget{ref8}{}B. J. Birch, D. J. Lewis, and T. G. Murphy, \emph{Simultaneous quadratic forms}, Amer. J. Math. \textbf{84} (1962), 110–115.
\item \hypertarget{ref9}{}J. Ax and S. Kochen, \emph{Diophantine problems over local fields. I}, Amer. J. Math. \textbf{87} (1965), 605–630.
\item \hypertarget{ref10}{}G. Terjanian, \emph{Un contre-exemple à une conjecture d'Artin}, C. R. Acad. Sci. Paris Sér. A-B \textbf{262} (1966), A612.
\item \hypertarget{ref11}{}J. Zahid, \emph{Zeros of $p$-adic forms}, J. Number Theory \textbf{129} (2009), 2439–2456, \href{https://doi.org/10.1016/j.jnt.2009.04.004}{DOI: 10.1016/j.jnt.2009.04.004}; preprint \href{https://arxiv.org/pdf/0807.2079v1\#page=4}{arXiv:0807.2079v1} (2008).
\item \hypertarget{ref12}{}D. B. Leep and W. M. Schmidt, \emph{Systems of homogeneous equations}, Invent. Math. \textbf{71} (1983), no. 3, 539–549.
\item \hypertarget{ref13}{}J. Zahid, \emph{Simultaneous zeros of a cubic and quadratic form}, J. London Math. Soc. (2011), \href{https://doi.org/10.1112/jlms/jdr018}{DOI: 10.1112/jlms/jdr018}; preprint \href{https://arxiv.org/pdf/1001.1055v1\#page=1}{arXiv:1001.1055v1} (2010).
\item \hypertarget{ref14}{}J. H. Dumke, \emph{Diophantine Equations in Many Variables}, Doctoral Dissertation, Georg-August-Universität Göttingen, 2014, \href{https://ediss.uni-goettingen.de/bitstream/11858/00-1735-0000-0023-992F-5/1/Diophantine\%20Equations\%20in\%20Many\%20Variables.pdf\#page=10}{eDiss PDF}.
\item \hypertarget{ref15}{}T. D. Wooley, \emph{Rational solutions of pairs of diagonal equations, one cubic and one quadratic}, Proc. London Math. Soc. \textbf{110} (2015), 325–356, \href{https://doi.org/10.1112/plms/pdu054}{DOI: 10.1112/plms/pdu054}; \href{https://www.math.purdue.edu/~twooley/publ/20140428pde.pdf\#page=2}{author's version PDF}.
\item \hypertarget{ref16}{}T. D. Wooley, \emph{On simultaneous additive equations, I}, Proc. London Math. Soc. (3) \textbf{63} (1991), no. 1, 1–34, \href{https://doi.org/10.1112/plms/s3-63.1.1}{DOI: 10.1112/plms/s3-63.1.1}.
\end{enumerate}

\par\medskip\begingroup\small\noindent\textbf{Contribution and verification.} Siyuan Li organized the project and maintains its public materials. Gemini 4 Neon led the investigation and wrote the first draft. GPT-6.3 Astra derived the explicit example in consultation and was used for formalization and internal checks. AI also assisted with preparation of this edition. Review to date was internal. No priority claim is made.\par\noindent\href{https://github.com/SatoriYoukai/artin-quadratic-cubic-counterexample/tree/552cf6150dd6f588d739da728968d7d49f1a8159}{Public project materials, revision \texttt{552cf6150d}.}\par\endgroup
\end{document}